\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,top=.83in,bottom=.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exact maximum number of tetrahedra in a 3-graph with independent neighbourhoods}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\K}{K^{(3)}}
\newcommand{\T}{\mathcal T}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\begin{document}
\begin{center}
{\Large\bfseries The exact maximum number of tetrahedra in a\\[3pt] 3-graph with independent neighbourhoods}\par
\vspace{7pt}{\small Proofs and People project draft \enspace$\cdot$\enspace November 2026}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000063}{\underline{Proofs and People project P000063}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
Falgas-Ravry and Vaughan used flag algebras to show that the largest asymptotic density of tetrahedra in a 3-graph with independent pair-neighbourhoods is $3/32$. We give an elementary proof and determine the exact maximum for every $n\ge4$, with the balanced complete four-partite 3-graph as the unique extremizer. The finite proof finds a tetrahedron whose four single-vertex replacement classes partition the extremal graph. A weighted version of the density argument also bounds the number of $k$-cliques when every pair-neighbourhood is $(k-1)$-clique-free.
\end{abstract}

\section{The problem and its history}
In a 3-uniform hypergraph $H$, write $N(x,y)=\{z:xyz\in H\}$ for the neighbourhood of a pair of distinct vertices. A set is independent if it contains no edge. Requiring every $N(x,y)$ to be independent is equivalent to forbidding $F_{3,2}=\{123,124,125,345\}$ as a subgraph. A \emph{tetrahedron} is a four-set spanning all four triples. We count unordered copies.
\begin{theorem}\label{exact}
For every $n\ge4$, an $n$-vertex 3-graph with independent pair-neighbourhoods contains at most
\[
 P_n=\prod_{j=0}^3\left\lfloor\frac{n+j}{4}\right\rfloor
\]
tetrahedra. Equality holds precisely for the complete four-partite 3-graph with part sizes differing by at most one, up to isomorphism.
\end{theorem}
Here a complete four-partite 3-graph has all triples from three distinct parts. The neighbourhood of a pair meeting two parts is the union of the other two, an independent set. A tetrahedron chooses one vertex per part, explaining the product in the theorem.

The edge-counting version of this problem has a different extremizer. Following work of Erd\H os and T. S\'os and of Mubayi and R\"odl \cite{mr}, F\"uredi, Pikhurko and Simonovits proved that the maximum edge density tends to $4/9$ \cite{fps03}. They determined the extremal construction for sufficiently large orders in \cite{fps05}: partition into $A,B$ and take all triples with exactly two vertices in $A$, with the part sizes chosen to maximize the count. That construction contains no tetrahedron. Falgas-Ravry and Vaughan instead optimized the tetrahedron density and obtained $3/32$, with a flag-algebra upper bound and the balanced four-partite construction for sharpness \cite[Theorem~24]{fv}.

Their result already implies the real bound $K\le n^4/256$ for the tetrahedron count $K$. Replace every vertex by $m$ independent copies and each edge by the complete tripartite 3-graph across its three classes. Pair-neighbourhoods stay independent and each tetrahedron lifts in $m^4$ ways. Letting $m$ tend to infinity gives $24K/n^4\le3/32$. This also settles the numerical maximum for $4\mid n$. Theorem~\ref{exact} determines the rounding in the other residue classes and forces the structure of every maximizer.

Two ideas from the earlier edge problem enter the elementary density proof. F\"uredi, Pikhurko and Simonovits \cite[Section~2]{fps03} duplicate vertices to equalize their degrees asymptotically and then count across an independent pair-neighbourhood of maximum size. In the proof of Claim~3.9 of \cite{fps05}, in the case $A=N(x,y)$, they apply Mantel's theorem to the intersection of the links of $x$ and $y$ on $A$. That graph is exactly the graph of pairs completing $xy$ to a tetrahedron. We apply their observation at every pair. Maximizing the weighted tetrahedron count then gives an upper bound of $1/2$ for the weight of an independent set. This makes the local Mantel estimate sharp after summing.

\section{An elementary proof of the density bound}\label{sec:density}
Give vertex $v$ weight $p_v\ge0$, write $p(S)=\sum_{v\in S}p_v$, and let $\T$ be the set of tetrahedra. For $x\ne y$ put
\[
 D_{xy}=\sum_{\{u,v\}:\,\{x,y,u,v\}\in\T}p_up_v .
\]
\begin{lemma}\label{pair}
For every pair $x,y$, we have $D_{xy}\le p(N(x,y))^2/4$.
\end{lemma}
\begin{proof}
Form the graph $G_{xy}$ on $N(x,y)$ in which $uv$ is an edge whenever $xyuv$ is a tetrahedron. If $a,b,c$ form a triangle in this graph, then $y,b,c\in N(x,a)$ by the tetrahedra $xyab$ and $xyac$. But $ybc$ is an edge by the tetrahedron $xybc$, contrary to independence. Mantel's theorem bounds the weighted edge count of a triangle-free graph of total vertex weight $s$ by $s^2/4$. For integer weights this follows by replacing vertices by independent sets of those sizes. Scaling handles rational weights, and continuity handles real weights.
\end{proof}

Choose weights summing to one that maximize $T=\sum_{Q\in\T}\prod_{v\in Q}p_v$. Such weights exist by compactness. We may assume $T>0$. This is the hypergraph Lagrangian applied to the four-sets in $\T$. The graph antecedent is the theorem of Motzkin and Straus \cite{ms}; see Keevash \cite[Section~3]{keevash} for weighting and blow-ups in hypergraph Tur\'an problems. Write $D_x=\partial T/\partial p_x$. Transferring weight between any two positive coordinates is feasible in both directions, so their partial derivatives agree. By homogeneity $\sum_xp_xD_x=4T$. Hence $D_x=4T$ on the support.

Let $A$ be an independent set of maximum weight $a$. Each tetrahedron contains at most two vertices of $A$, so
\[
 4aT=\sum_{x\in A}p_xD_x
     =\sum_{Q\in\T}|Q\cap A|\prod_{v\in Q}p_v\le 2T .
\]
It follows that $a\le1/2$. Every pair-neighbourhood is independent and therefore has weight at most $a$. Fix a positive-weight $x\in A$. Each tetrahedron through $x$ has at least two vertices outside $A$. Lemma~\ref{pair} now gives
\[
 8T=2D_x\le\sum_{y\notin A}p_yD_{xy}
       \le(1-a)\frac{a^2}{4}\le\frac1{32}.
\]
The function $a^2(1-a)$ increases on $[0,1/2]$. Taking uniform weights gives $K\le n^4/256$. Dividing by $\binom n4$ and using the balanced construction recovers the sharp limiting density $3/32$.

\section{Finding four parts in an extremizer}
The uniform bound above leaves a gap of order $n^2$ for some residue classes. To close it, we count vertices that can replace one vertex of a tetrahedron. In a complete four-partite graph, the replacement sets of any tetrahedron are precisely its four parts. We first show that an extremal graph has a tetrahedron for which at most one vertex is missed, then exclude that last possibility.
\subsection{What a vertex can see from a tetrahedron}
For a tetrahedron $Q=\{q_1,q_2,q_3,q_4\}$, define
\[
 A_i(Q)=\{w:(Q\setminus\{q_i\})\cup\{w\}\text{ is a tetrahedron}\},\qquad
 U(Q)=\bigcup_{i=1}^4 A_i(Q).
\]
In particular $q_i\in A_i(Q)$. View the link of a vertex $w$ on $Q$ as the graph containing $q_iq_j$ if $wq_iq_j$ is a triple. When $w\in Q$ the link is a triangle on $Q\setminus\{w\}$. For $w\notin Q$ it has no two disjoint edges: $wq_1q_2$ and $wq_3q_4$ would put the edge $wq_3q_4$ in $N(q_1,q_2)$. It has no three-edge star either, since the leaves would form an edge inside the neighbourhood of $w$ and the centre. Thus its edges are pairwise intersecting, and three such edges must form a triangle. A triangle misses exactly the index $i$ for which $w\in A_i(Q)$. The four classes are disjoint. A vertex in $U(Q)$ lies in three of the six neighbourhoods $N(q_i,q_j)$; a vertex outside lies in at most two.

For any $i,j$, the union $A_i(Q)\cup A_j(Q)$ is independent. Choose two distinct indices $h,\ell$ outside $\{i,j\}$: the whole union lies in $N(q_h,q_\ell)$. In particular, if a tetrahedron contains two vertices of one class, its two other vertices both lie outside $U(Q)$.

\subsection{Counting ordered extensions}
Let $K>0$ and put $t=24K/n^4$. Choose a uniformly random ordered tetrahedron $(X_1,X_2,X_3,X_4)$ and write $Q$ for its underlying set. Define
\[
 r=\E\big[1-|U(Q)|/n\big],\qquad
 d_2=|N(X_1,X_2)|/n,\qquad
 d_3=\big|\{z:X_1X_2X_3z\text{ is a tetrahedron}\}\big|/n .
\]
Averaging over the orders of each fixed $Q$ and applying the preceding observations gives
\begin{equation}\label{means}
 \E d_2\le(3-r)/6,\qquad \E d_3=(1-r)/4,\qquad
 g(r):=(3-r)(1-r)/24 .
\end{equation}
Indeed the sum of the six pair-neighbourhood sizes is at most $3|U|+2(n-|U|)$. The sum of the four triple-extension counts is exactly $|U|$.

We will discard first pairs with few completions. The reciprocal-extension weighting used below is also used by Kr\'al', Norin and Volec \cite[Lemma~2]{knv} to count induced cycles: an ordered configuration is assigned the product of the reciprocals of its successive numbers of choices. Here we condition the first pair on avoiding a set associated with one fixed tetrahedron.
\begin{lemma}\label{sampling}
For $B\subseteq V(H)^2$, put $b=|B|/n^2$ and $a=\pr((X_1,X_2)\in B)$. If $a,b<1$, then $t(1-a)^3\le(1-b)g(r)$.
\end{lemma}
\begin{proof}
Choose the first ordered pair uniformly outside $B$, the third vertex uniformly in its neighbourhood, and the fourth uniformly among the extensions of that triple to a tetrahedron. Stop if the pair repeats a vertex or a required choice is empty. Each eligible ordered tetrahedron has probability $1/[n^4(1-b)d_2d_3]$. Summing over them gives
\[
 1\ge \frac{t(1-a)}{1-b}\,
 \E\!\left[\frac1{d_2d_3}\,\middle|\,(X_1,X_2)\notin B\right].
\]
For positive random variables $Y,Z$, H\"older's inequality applied to the cube roots of $Y,Z,1/(YZ)$ yields $\E Y\,\E Z\,\E[1/(YZ)]\ge1$. Under the displayed conditioning each mean of $d_i$ is at most $\E d_i/(1-a)$. Substitute these bounds and use \eqref{means}.
\end{proof}
Taking $B$ to be the diagonal yields $t\le(1-1/n)g(r)$. To improve this, choose $Q_0$ for which $W=V(H)\setminus U(Q_0)$ has size at most $rn$. Write $A_i=A_i(Q_0)$ and put $B=\bigcup_i A_i^2$. The anchor $Q_0$ supplies ordered pairs outside $B$, so $a,b<1$. Cauchy--Schwarz gives $b\ge(1-r)^2/4$. For a distinct pair $x,y$ in the same class, every completing pair belongs to $W$, where the completion graph is triangle-free by Lemma~\ref{pair}. Thus at most $|W|^2/2$ \emph{ordered} pairs complete it, and $ta\le br^2/2$. Since $(1-a)^3\ge1-3a$, Lemma~\ref{sampling} gives
\[
 t\le(1-b)g(r)+3br^2/2.
\]
Together with $t\le g(r)$ and the lower bound for $b$, this gives
\begin{equation}\label{fr}
 t\le f(r):=g(r)-\frac{(1-r)^2}{4}\max\{g(r)-3r^2/2,0\}.
\end{equation}

\subsection{The rounding estimate}
\begin{lemma}\label{near}
If $K\ge P_n$, some tetrahedron $Q$ satisfies $|V(H)\setminus U(Q)|\le1$.
\end{lemma}
\begin{proof}
If every tetrahedron misses at least two vertices, then $r\ge2/n$. We first check that $f$ is decreasing on $[0,1]$. The decreasing function $g(r)$ meets $3r^2/2$ between $1/5$ and $1/4$. Above the crossing $f=g$. Below it, expansion gives
\[
 f(r)=3/32-rL(r)/96,\qquad L(r)=6-28r+66r^2-35r^3.
\]
On $[0,1/4]$, $(rL(r))'\ge6-56r+163r^2>0$ by the negative discriminant. For $n\ge12$, we have $2/n\le1/6$. Also $L$ decreases on $[0,1/6]$ and $L(1/6)=649/216>3$. Hence
\[
 t\le f(2/n)<3/32-1/(16n)\le3/32-3/(4n^2)\le24P_n/n^4.
\]
For the final inequality, write $s=n\bmod4$, $u=1/n$. The ratio $P_n/(n/4)^4$ is $1$ for $s=0$, $(1-4u^2)^2$ for $s=2$, and $1-6u^2\pm8u^3-3u^4$ for $s=1,3$. These are at least $1-8u^2$ for $u\le1/12$.

For $4\le n\le11$, $t\le(1-1/n)g(2/n)$ yields the integer upper bound $\lfloor n(n-1)(n-2)(3n-2)/576\rfloor$. The following values give a strict contradiction in every case.
\[
\begin{array}{c|rrrrrrrr}
 n &4&5&6&7&8&9&10&11\\ \hline
 \text{upper bound with two missed vertices} &0&1&3&6&12&21&35&53\\
 P_n &1&2&4&8&16&24&36&54
\end{array}
\]
\end{proof}

\subsection{Eliminating the last vertex}
Take an extremizer, so $K\ge P_n$. Fix $Q$ given by Lemma~\ref{near} and use its four replacement classes. Suppose there is exactly one vertex $w$ outside their union. Set $P=\prod_i|A_i|$ and $p=\min_i |A_i|\ge1$. Write $C$ for the number of tetrahedra avoiding $w$ and $D$ for the number through $w$. All tetrahedra counted by $C$ choose one vertex from each class, and the other three vertices of a tetrahedron through $w$ belong to three distinct classes.

For each of the $P$ transversal four-sets $S$, count its triples $T$ for which $T\cup\{w\}$ is a tetrahedron. Every tetrahedron through $w$ contributes to at least $p$ choices of $S$. Each $S$ contributes at most two triples. Indeed, if $wabc$ and $wabd$ are tetrahedra, then $acd$ cannot be an edge, since $a,c,d\in N(w,b)$. Similarly $bcd$ cannot be an edge. This also shows that a transversal $S$ which is itself a tetrahedron contributes at most one. The anchor $Q$ contributes zero because $w\notin U(Q)$. We obtain
\[
 pD\le 2(P-C)+C-1=2P-C-1 .
\]
Since $C\le P$ and $p\ge1$, this implies
\[
 K=C+D\le P+P/p-1/p<P+P/p\le P_n.
\]
The product $P+P/p$ is obtained by adding $w$ to a smallest class. Among four positive integers of sum $n$, transferring one unit from a largest to a smallest increases the product whenever their sizes differ by at least two. This proves the last inequality and gives a contradiction.

We conclude that the classes cover $V(H)$. Their pairwise unions are independent, so all edges meet three distinct classes. Consequently $K\le\prod_i|A_i|\le P_n$. Equality forces balanced sizes and makes every transversal four-set a tetrahedron. Every triple from distinct classes extends to such a four-set since each class contains its anchor vertex. All such triples are therefore edges, proving Theorem~\ref{exact}.

\section{Counting larger cliques}\label{larger}
Falgas-Ravry \cite[Definition~33]{fr} defines the \emph{co-spanned} 3-graph $F(J)$ by adjoining two new vertices $x,y$ to $J$ and adding the edges $xyz$ for every $z\in V(J)$. Thus $F_{3,2}=F(\K_3)$. His parameter in that setting is the codegree density \cite[Problem~34 and Proposition~35]{fr}. The weighted proof in Section~\ref{sec:density} gives a sharp clique-counting result for the same forbidden configurations.
\begin{theorem}\label{kbound}
Let $k\ge4$. If a 3-graph $H$ on $n$ vertices contains no co-spanned $\K_{k-1}$, then it has at most $(n/k)^k$ copies of $\K_k$. The complete balanced $k$-partite 3-graph attains equality for $k\mid n$.
\end{theorem}
For a $k$-uniform family $\F$, let $S_{\F}(x,y)$ be the set of vertices $z$ for which some member of $\F$ contains the three distinct vertices $x,y,z$. Consider the condition
\begin{equation}\label{cond}
 |S_{\F}(x,y)\cap E|\le k-2 \qquad(x\ne y,\ E\in\F).
\end{equation}
At $k=3$, this says that no two vertices in the neighbourhood of a pair occur together in an edge. It is precisely cancellativity for triple systems: for distinct triples $B,C$, a third triple can contain $B\triangle C$ only when $B,C$ share two vertices. Bollob\'as determined the exact finite maximum in this case \cite{boll}; Keevash and Mubayi \cite{km} give a short link-based proof and stability results. The following bound recovers its weighted consequence at $k=3$.

\begin{proposition}\label{weighted}
If $k\ge3$ and a family $\F$ of $k$-sets satisfies \eqref{cond}, then for nonnegative vertex weights $p_v$ summing to one,
$\sum_{E\in\F}\prod_{v\in E}p_v\le k^{-k}$.
\end{proposition}
\begin{proof}
We induct on $k$, treating the pair completions explicitly at ranks three and four. Choose maximizing weights, let $T$ be the displayed sum, and suppose $T>0$. Define $D_x,D_{xy}$ by summing the weight products of the remaining vertices over edges containing the indicated vertices. The same first-derivative calculation as before gives $D_x=kT$ at every positive-weight vertex. Among the sets $S_\F(u,v)$ choose one, $A$, of maximum weight $a$. We have $a>0$ because some edge has positive weight in every coordinate. By \eqref{cond},
\[
 kaT=\sum_{x\in A}p_xD_x\le (k-2)T,\qquad a\le(k-2)/k .
\]

For any pair $x,y$, let $L=\{E\setminus\{x,y\}:x,y\in E\in\F\}$, a $(k-2)$-uniform family supported on $S=S_\F(x,y)$. We claim
\[
 D_{xy}\le \big(p(S)/(k-2)\big)^{k-2}.
\]
For $k=3$ we have equality. For $k=4$, a triangle $ab,ac,bc$ in $L$ would put the three vertices $y,b,c$ of $xybc$ in $S_\F(x,a)$, violating \eqref{cond}. Apply weighted Mantel. For $k\ge5$, fix a pair $u,v$ covered by $L$. Then $S_\F(u,v)$ contains both $x,y$ as well as $S_L(u,v)$. Apply \eqref{cond} to $E'\cup\{x,y\}$ for any $E'\in L$ to get $|S_L(u,v)\cap E'|\le k-4$. Uncovered pairs have empty $S_L(u,v)$. Thus $L$ satisfies the same condition at rank $k-2$. Scaling its weights to sum to one and applying induction proves the claim. If $p(S)=0$, both sides vanish.

Fix a positive-weight $x\in A$. Every edge through $x$ has at least two vertices outside $A$. Hence
\[
 2kT\le\sum_{y\notin A}p_yD_{xy}
       \le(1-a)\left(\frac{a}{k-2}\right)^{k-2}
       \le\frac{2}{k^{k-1}}.
\]
The last inequality follows because $a^{k-2}(1-a)$ increases on $[0,(k-2)/k]$. This proves the proposition.
\end{proof}
Apply Proposition~\ref{weighted} to the family of vertex sets of $k$-cliques of $H$. We have $S_\F(x,y)\subseteq N_H(x,y)$. If a member $E$ met this set in $k-1$ vertices, those vertices would span a $(k-1)$-clique in $N_H(x,y)$, giving a co-spanned clique. The same argument applies if all $k$ vertices lie there. Thus \eqref{cond} holds, and uniform weights prove Theorem~\ref{kbound}. A cross-pair of the complete $k$-partite construction has a neighbourhood supported on only $k-2$ classes. Each $k$-clique chooses one vertex in each class, proving sharpness. The exact rounding and classification in Theorem~\ref{exact} are established here for $k=4$.

\paragraph{Provenance.} This project draft and its proposed proofs were generated with OpenAI's ChatGPT/Codex in response to prompts by Jonathan Noel. It is offered for independent checking and development by a Proofs and People team. The literature search located the antecedents cited here. Priority for the all-orders classification and the larger-clique statement remains to be checked.

\end{document}